\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The supersingular locus at Iwahori level in odd Siegel genus}}
\newtheorem{theorem}{Theorem}

\newcommand{\SI}{\mathcal{S}_I}
\newcommand{\Adm}{\operatorname{Adm}}
\newcommand{\Fl}{\operatorname{Fl}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GSp}{\mathrm{GSp}}

\newcommand{\val}{\operatorname{val}}
\newcommand{\cl}{\mathcal Y}
\title[The supersingular locus at Iwahori level in odd genus]{The supersingular locus in Siegel modular varieties of odd genus with Iwahori level structure}

 \author{Jiangwei Xue}

\address{School of
  Mathematics and Statistics, Wuhan University, Luojiashan, 430072,
  Wuhan, Hubei, P.R. China}

\email{xue\_j@whu.edu.cn}

\date{December 6, 2026}
\begin{document}
\begin{abstract}
Görtz and Yu studied the supersingular locus $\mathcal{S}_I$ in the Siegel moduli space $\mathcal{A}_{g,I}$ of genus $g$ with full Iwahori level $I$ at $p$ (\emph{Math. Ann.} \textbf{353} (2012), 465--498).
They determined its dimension for even $g$ and gave lower and upper bounds for odd $g$.
We prove that their lower bound is sharp for every odd $g=2r+1$, so that $\dim\mathcal{S}_I=r(2r+1)$.
For odd $g\ge3$, exactly two top-dimensional components lie over each superspecial point of $\mathcal{A}_g$ under the map forgetting the Iwahori level.
One is the full flag variety for $\mathrm{SL}_g$. The other is universally homeomorphic to a projective-line bundle over a flag bundle on a smooth Hermitian hypersurface.
We describe all top-dimensional components in genus three and index them in arbitrary odd genus by Deligne--Lusztig reduction and arithmetic double cosets.
\end{abstract}
\maketitle

Let $p$ be a prime and $k=\overline{\mathbb F}_p$. Denote by $\mathcal{A}_{g,I}$ the Siegel moduli space over $k$ of principally polarized abelian varieties of dimension $g$ with full Iwahori level $I$ at $p$ and a fixed full symplectic level $N\ge3$ prime to $p$.
Following Görtz and Yu \cite{GY}, we suppress the genus and put $\mathcal{A}_I\coloneqq\mathcal{A}_{g,I}$.
Let $\SI\subset\mathcal{A}_I$ be the supersingular locus, with its reduced structure. The map $\pi_0\colon\mathcal{A}_I\to\mathcal{A}_g$ forgets the Iwahori flag and retains the initial principally polarized abelian variety and its prime-to-$p$ level.

\begin{theorem}\label{thm}
For odd $g$,
\[
              \dim \SI=\frac{g(g-1)}2.
\]
Consequently, in all genera $\dim\SI=g\lfloor g/2\rfloor$.
\end{theorem}

Görtz and Yu prove the even case and exhibit in odd genus components isomorphic to the full flag variety for $\mathrm{SL}_g$ \cite[Theorem~1.1 and Propositions~8.9--8.11]{GY}. This gives the required lower bound. Their upper bound in odd genus is $(g^2-1)/2$, the dimension of the $p$-rank zero locus. Bonan computed equality with the lower bound in genus five \cite[\S3.2]{Bonan}. We prove the matching upper bound by treating all Kottwitz--Rapoport (KR) strata meeting $\SI$.

\section{Reduction to a unipotent orbit intersection}\label{sec:unipotent}
Set $G=\GSp_{2g}$ and $\mu=(1^{(g)},0^{(g)})$. Write $[b]$ for the basic class of similitude valuation one. All slopes in the standard representation are $1/2$. For $p>2$, Rapoport--Zink uniformization of the basic locus \cite[Theorem~6.30]{RZ} and the identification of the perfected special fiber of the Siegel Rapoport--Zink space with the affine Deligne--Lusztig locus give
\begin{equation}\label{global}
   \dim\SI=\max_{x\in\Adm(\mu)}\dim X_x(b).
\end{equation}
Here $X_x(b)$ parametrizes cosets $aI$ with $a^{-1}b\sigma(a)\in IxI$, where $\sigma$ is Frobenius. The union of these loci is denoted by $X(\mu,b)$. He and Qingchao Yu give a dimension formula for this union under a superregularity hypothesis on $\mu$ \cite[Theorem~6.1]{HY}. On the diagonal torus of $\GSp_{2g}$, write $\varepsilon_i$ for the $i$th diagonal character ($1\le i\le g$) and $\varepsilon_0$ for the similitude character. The last simple root is $\alpha_g=2\varepsilon_g-\varepsilon_0$. Both $\varepsilon_g$ and $\varepsilon_0$ evaluate to $z$ on $\mu(z)=\operatorname{diag}(zI_g,I_g)$. Thus $\langle\alpha_g,\mu\rangle=1$ and $\langle\alpha_i,\mu\rangle=0$ for $i<g$. This minuscule cocharacter lies outside the superregular range.

The discrete quotients in uniformization preserve dimension, as does perfection. For the local identification see \cite[Proposition~5.1 and Remark~5.2]{GHN}, using admissibility for the split Siegel local model, or the explicit statement \cite[Proposition~3.2.3]{Bonan}.

For completeness, the direction $\dim\SI\le\max_x\dim X_x(b)$ used below also has a direct field-theoretic justification, valid in particular for $p=2$. Take a geometric generic point of a component $W$ over $\Omega=\overline{k(W)}$. There is an isogeny from a constant superspecial product $E^g$ to its first abelian variety $A_0$. The prime-to-$p$ part of the kernel descends to $k$, since it is a subgroup of a constant finite étale group. Dividing it out gives an abelian variety $B/k$ and a $p$-power isogeny $B_\Omega\to A_0$. The pullback of the principal polarization to $B$ descends to $k$ by invariance of $\operatorname{Hom}$ of abelian varieties under extension of algebraically closed fields. Fix this form and a symplectic basis of the rational Dieudonné module of $B$. The isogenies from $B$ to the members of the chain give, in this fixed isocrystal, a polarized chain of Dieudonné lattices. Its Hodge relative position belongs to $\Adm(\mu)$ by the Siegel local model. This gives a point of the mixed-characteristic affine Deligne--Lusztig locus over $\Omega$.

Let $K\subset\Omega$ be the algebraic closure in $\Omega$ of the residue field of the image of this point. Its transcendence degree over $k$ is at most $\max_x\dim X_x(b)$, since the locus is locally perfectly of finite type. The framed lattices are defined over the perfect field $K$. Under integral Dieudonné theory their positions relative to the fixed lattice of $B$ recover the kernels of $B\to A_i$ as subgroup schemes of $B[p^d]$ for a common $d$. These kernels therefore descend to $K$. Taking their quotients recovers the chain over $K$. Its polarizations descend by the same invariance of $\operatorname{Hom}$, and its auxiliary level descends since $K$ is algebraically closed. Hence the original moduli point is defined over $K$. This gives $\dim W\le\operatorname{trdeg}_k K$, as required.

We may compute the right side over $L=k((t))$, with $\sigma$ the coefficient Frobenius and $\mathcal O=k[[t]]$. Indeed, He's dimension-equals-degree theorem \cite[Theorem~6.1]{HeDim}, in the class-polynomial formulation of Xuhua He, Sian Nie and Qingchao Yu \cite[Theorem~3.2]{HNY}, expresses each dimension in terms of affine Hecke class polynomials and the Newton point. The split affine Weyl datum, its Frobenius action and the Newton and Kottwitz labels of affine conjugacy classes coincide in the two characteristics. Thus both dimensions and emptiness agree term by term.

Use the basis $e_1,\ldots,e_{2g}$ with the alternating form pairing $e_i$ with $e_{i^*}$, where $i^*=2g+1-i$, with coefficients $\pm1$. Take the Iwahori $I$ upper triangular modulo $t$. Its periodic lattice chain $\Lambda_\bullet$ is obtained from the standard lattice and the ascending residual coordinate flag. A necessary condition for $mI$ to lie in
\[
           \cl=\bigcup_{x\in\Adm(\mu)} IxI/I
\]
is that $t\Lambda\subset m\Lambda\subset\Lambda$ at every vertex $\Lambda$ of this chain. Both inclusions hold for every translation by a Weyl conjugate of $\mu$, are invariant under the Iwahori actions, and are closed conditions. In particular, with $[P]=1$ or $0$ according as $P$ holds or fails,
\begin{equation}\label{iw}
            \val(m_{ij})\ge [i>j].
\end{equation}
Indeed a chain-preserving matrix is integral on the standard lattice and preserves the residual coordinate flag.

Write $g=2r+1$. Use the standard parabolic preserving an isotropic partial flag in dimensions $2,4,\ldots,2r$. Its Levi is $M\simeq\GL_2^r\times\GSp_2$. Choose the representative $b$ in the subgroup $\Omega_M$ of elements of Levi length zero for the basic Levi class with determinant valuation one on the $r$ factors and similitude valuation one on the middle plane. In the first $r$ planes and the middle plane take a length-zero two-coordinate swap with exponents $0,1$. On the dual planes use the similitude dual. The resulting $b$ has all slopes $1/2$ and represents the required $G$-class.

We use the parabolic dimension formula \cite[Proposition~12.1.1(3)]{GHKR}. Its correction $\langle\rho,\nu+\nu_{\rm dom}\rangle$ vanishes because $\nu$ is central in $G$. For each finite Weyl translate of the parabolic occurring there, denote its Levi and radical by $M'$ and $N$. In the unpermuted coordinate numbering the block order now reads
\begin{equation}\label{blocks}
         A_1,\ldots,A_r,C,A_r^*,\ldots,A_1^*.
\end{equation}
Each block has two indices, $C=C^*$, and $A_i^*$ is the set of dual indices of $A_i$. The radical is block upper unitriangular and symplectic. The formula bounds $\dim X_x(b)$ by the maximum of
\[
   \dim\big((IxI/I)\cap NyI/I\big)+\dim X_y^{M'}(b')
\]
over the indicated parabolics and surviving Levi positions $y$; here $b'$ is the corresponding conjugate of $b$. We justify explicitly which Levi positions can survive.

If $nyI\in\cl$ for $n\in N(L)$, the two lattice inclusions pass to the associated graded of the coordinate block filtration. The diagonal blocks of $ny$ are those of $y$. Thus on each two-dimensional graded piece $y$ preserves the induced two-vertex periodic chain and its image contains $t$ times the chain. The same is true for any representative in $I_{M'} y I_{M'}$, with $I_{M'}=I\cap M'$. If $X_y^{M'}(b')$ is nonempty there is such a representative whose associated semilinear map $\Phi$ has both slopes $1/2$ on every block. On a vertex lattice $D$ in a block, $\Phi$ has determinant valuation one. Its reduction on $D/tD$ has rank one and is nilpotent: some power sends $D$ into $tD$, since its slopes are positive. Its image and kernel are the same line and this is its only stable line. If $D_1$ is the intermediate lattice in $D\supset D_1\supset tD$, it follows that $\Phi D=D_1$ and $\Phi D_1=tD$. For the second equality, the kernel calculation gives inclusion and both sides have colength two in $D$. Hence $y$ has Levi length zero and advances the chain by one step in each plane. A length-zero affine Deligne--Lusztig variety, when nonempty, has dimension zero (also immediate from the dimension formula for minimal-length elements).

Let $z$ exchange the two indices in every block. In our upper triangular convention, the length-zero shift just found has a monomial representative $y$ with
\begin{equation}\label{lambda}
     y e_{z(j)}=\pm t^{\lambda_j}e_j,\qquad \lambda_j=[j>z(j)].
\end{equation}
In fact, on a pair $a<b$ the intermediate lattice reduces to the line $ke_a$ and is spanned by $e_a,t e_b$. The swap sends $e_b$ to $\pm e_a$ and $e_a$ to $\pm t e_b$. We have $z(i^*)=z(i)^*$ and $\lambda_{i^*}=1-\lambda_i$. It remains to bound $\dim(\cl\cap NyI/I)$ for each order \eqref{blocks}. For this upper bound we may enlarge $\cl$ by imposing only \eqref{iw}.

\section{Coordinates and the linear bound}
Call a pair $(i,j)$ an entry of the radical when the block of $i$ precedes that of $j$ in \eqref{blocks}. Its mate is $(j^*,i^*)$. A root $\alpha$ of $N$ corresponds to one orbit of entries under this involution. In the standard matrix representation its root subgroup $u_\alpha(f)$ has off-diagonal entries $\pm f$ in these positions. A fixed entry gives a long root and has one such entry. In particular this description works also at $p=2$.

By \eqref{iw} and \eqref{lambda}, a necessary entry bound on $n$ is
\begin{equation}\label{h}
       \val(n_{ij})\ge h_{ij},\qquad h_{ij}=[i>z(j)]-\lambda_j .
\end{equation}
The stabilizer $N(L)\cap yIy^{-1}$ in the orbit has its $\alpha$-root subgroup at valuation
\begin{equation}\label{H}
       H_{ij}=[z(i)>z(j)]+\lambda_i-\lambda_j.
\end{equation}
This follows by applying the Iwahori entry bound to $y^{-1}u_\alpha(f)y$. The two mates give the same $H_{ij}$. Also $H_{ij}\ge h_{ij},h_{j^*i^*}$, since the stabilizer carries $y$ to its own coset and $y$ satisfies \eqref{iw}.

Here is a finite-dimensional parameter space on which to impose the equations. Choose a positive system containing the roots of $N$ and order these roots by increasing height. The ordered product $n=\prod_\alpha u_\alpha(f_\alpha)$ gives polynomial coordinates on the split unipotent group $N$. Every right coset of $N(L)\cap yIy^{-1}$ has a representative of this form with $f_\alpha$ a finite Laurent polynomial involving only powers below $H_\alpha$. To obtain it, successively right-multiply by a root element of valuation at least $H_\alpha$ to remove the tail in that coordinate. Commuting past other root factors affects only roots of greater height. The entry bound on $ny$ is invariant under this operation, as it means that $ny$ preserves the standard lattice chain. For a normalized representative satisfying \eqref{h}, all its matrix entries have valuation at least $-1$. The inverse of the ordered root parametrization is polynomial in the entries, so all $f_\alpha$ have a uniform lower valuation bound $-D$, depending only on the rank and order. Increase $D$ if necessary so that all the $h_{ij}$ are at least $-D$.

In the resulting finite affine coefficient space, let $Z$ be the closed locus cut out by \eqref{h} on the matrix product $n$. The morphism $Z\to NyI/I$ given by these bounded Laurent matrices has image containing the intersection to be bounded. A cocharacter of the center of $M'$ that is strictly positive on $N$ contracts this affine space to its origin and preserves $Z$. Such a cocharacter assigns strictly decreasing positive weights on $A_1,\ldots,A_r$, zero on $C$ and opposite weights on their duals. Each component of $Z$ contains the origin, since the acting torus is connected. Thus the ordinary tangent cone $T$ of $Z$ at the origin has dimension $\dim Z$.

In degree one the matrix $n-1$ has entries $\pm f_\alpha$ at the positions of $\alpha$. The linear terms of \eqref{h} therefore put $T$ in the coordinate subspace $V$ with
\begin{equation}\label{d}
      D_0:=\dim V=\sum_{\alpha}d_{ij},
      \qquad d_{ij}=H_{ij}-\max\{h_{ij},h_{j^*i^*}\}.
\end{equation}
Here one representative is used for each root. Written in terms of the two index pairs only, its contribution is
\begin{equation}\label{contribution}
 d_{ij}=[z(i)>z(j)]+
 \min\big\{\lambda_i-[i>z(j)],\ 1-\lambda_j-[z(i)>j]\big\}.
\end{equation}
In particular all the following counts involve at most six indices at a time.

\section{Counting the contributions}
For two two-element blocks $A,B$ with $A$ preceding $B$ in the parabolic order, sum \eqref{contribution} over the four entries $A\times B$. Reading their four endpoints in increasing \emph{coordinate} order gives the following six possibilities:
\[
\begin{array}{c|rrrrrr}
\text{order}& AABB& ABAB& ABBA& BAAB& BABA& BBAA\\ \hline
\sum d_{ij}&1&2&1&1&2&1 .
\end{array}
\]
These values follow by exchanging the two letters of each kind under $z$ and assigning $\lambda=0,1$ to their first and second occurrences. For $i<j$, the independent roots between factors $A_i$ and $A_j$ have representatives in $A_i\times A_j$ and $A_i\times A_j^*$. Consequently an unordered pair of factors contributes at most four.

For the roots belonging to one $A=A_i$ together with the central plane, relabel the six indices of $A,C,A^*$ in increasing order from $1$ to $6$. Thus $j^*=7-j$ in this table. Put $C=\{c,7-c\}$ with $c\le3$. The four entries of $A\times C$ and the three root orbits of $A\times A^*$ account for all remaining contributions for $A$. For $A=\{a,b\}$ with $a<b$, take $(a,a^*),(b,b^*),(a,b^*)$ for the latter three roots. Substitution in \eqref{contribution} gives the exhaustive table
\[
\begin{array}{cc|rr@{\qquad}cc|rr}
 c&A&A\times C&A\times A^*&c&A&A\times C&A\times A^*\\ \hline
 1&23&1&1&2&36&2&1\\
 1&24&1&2&2&46&2&1\\
 1&35&1&1&3&12&1&1\\
 1&45&1&1&3&15&1&2\\
 2&13&2&1&3&26&1&1\\
 2&14&2&2&3&56&1&1
\end{array}
\]
Here $14$, for example, means $\{1,4\}$. For each $c$ there are exactly four choices, one endpoint from each of the other two dual pairs. For each block the sum of its two contributions is at most three except in the order
\begin{equation}\label{exc}
     A=\{1,4\},\qquad C=\{2,5\},\qquad A^*=\{3,6\}.
\end{equation}
Call $A_i$ exceptional when its relative order is \eqref{exc}, and write $q$ for the number of exceptional blocks. We have proved
\begin{equation}\label{linear}
                  D_0\le4\binom r2+3r+q.
\end{equation}

\section{The quadratic equations}
We show $\dim T\le D_0-q$. The point is that the alternating form gives a separate equation for each occurrence of \eqref{exc}, even when the indices of many such blocks interlace.

Fix one exceptional block and use the relative labels of \eqref{exc}. All indices outside this set retain their roles in the full matrix. For the two rows $1,4$ of $n$, the identity $nJ^{-1}n^{\mathsf t}=J^{-1}$, where $J$ represents the alternating form, gives zero for their pairing. In these relative labels $1^*=6$ and $4^*=3$. Expanding the row pairing about the identity therefore gives the linear terms $(J^{-1})_{34}n_{13}+(J^{-1})_{16}n_{46}=\pm n_{13}\pm n_{46}$. By \eqref{h}, $h_{13}=h_{46}=0$. Thus, on $Z$, the coefficient of $t^{-1}$ in the sum of the \emph{quadratic} terms of the row pairing vanishes. Equivalently use the coefficient of $t^{-1}$ in
\[
                \big((n-1)J^{-1}(n-1)^{\mathsf t}\big)_{1,4}.
\]
It is an equation on $Z$ with no constant or linear term in the Laurent coefficient parameters. Its degree-two part consequently vanishes on the ordinary tangent cone. This argument uses the entry constraints on the full $n$, so that quadratic corrections hidden inside $n_{13}$ or $n_{46}$ do not affect the conclusion.

Let $P\subset V$ be the coordinate subspace obtained by setting to zero the root coordinates linking \emph{distinct} noncentral factors $A_i,A_j$ (including those involving their dual blocks). On $P$ all terms of this quadratic form from outside $A,C,A^*$ vanish. Indeed, in its degree-two part each off-diagonal entry is replaced by its linear root coordinate. The two rows have zero entries in their own diagonal block in $n-1$. Therefore the only surviving pairing is the determinant of the two central columns, up to a sign. Here are the relevant degrees from \eqref{h}--\eqref{H}; the column headed $h'$ refers to the mate:
\[
\begin{array}{c|rrrrrr}
 (i,j)&(1,2)&(1,5)&(4,2)&(4,5)&(1,3)&(4,6)\\ \hline
 h_{ij} &0&-1&0&0&0&0\\
 h'     &0&-1&0&0&0&0\\
 H_{ij} &0&0&1&0&0&0
\end{array}
\]
Thus the degree-two equation on $P$ is precisely
\[
             \pm u_A v_A=0,
\]
where $u_A$ is the coefficient of $t^{-1}$ at $(1,5)$ and $v_A$ the coefficient of $t^0$ at $(4,2)$ in the linearized matrix. They are independent coordinate variables of $P$. For different exceptional $A$ their pairs of variables are disjoint, since each root defining $u_A$ or $v_A$ joins the central plane to the noncentral factor indexed by $A$. Consequently $T\cap P$ is contained in a union of coordinate subspaces of $P$ of codimension $q$, obtained by setting one variable in each pair to zero.

Finally every irreducible component of the ordinary cone $T$ contains its vertex. Intersect a component of maximal dimension with $P$, which is cut out in $V$ by $\operatorname{codim}_V P$ linear equations. The dimension inequality for intersections gives
\[
 \dim T-\operatorname{codim}_V P
       \le \dim(T\cap P)\le \dim P-q.
\]
It follows that $\dim Z=\dim T\le D_0-q$. This proof of simultaneous codimension uses only coefficients $\pm1$ and applies in characteristic two.

Combining this bound with \eqref{linear}, parabolic reduction, and the global upper bound of Section~\ref{sec:unipotent} gives
\[
        \dim\SI\le4\binom r2+3r=2r^2+r=\frac{g(g-1)}2.
\]
The flag-variety components give the reverse inequality. The argument includes $r=0$ with empty sums. This proves Theorem~\ref{thm}.

\section{All top components over a fixed superspecial point}\label{sec:superspecial-fiber}

For $g=1$, the components are the individual supersingular points. For the rest of the paper let $g\ge3$ be odd and put
\begin{equation}\label{dimension}
             d\coloneqq\dim\SI=\binom{g}{2}.
\end{equation}
By Theorem~\ref{thm}, every closed irreducible subvariety of dimension $d$ in a fiber of $\pi_0$ over a supersingular point is an irreducible component of $\SI$. We first apply this observation when the initial abelian variety is superspecial.

\begin{theorem}\label{vertical}
For each superspecial point $A\in\mathcal A_g(k)$ there are exactly two irreducible components of $\SI$ of dimension $d$ contained in $\pi_0^{-1}(A)$. The first is $\Fl(k^g)$. The second is universally homeomorphic to
\[
  \Fl_{H}(\mathcal U)\ \mathop{\times}_{H}\
              \mathbb P_{H}(\mathcal U^\perp/\mathcal U),
  \qquad H=\{x_1^{p+1}+\cdots+x_g^{p+1}=0\}\subset\mathbb P^{g-1},
\]
where $\mathcal U$ is the rank $g-1$ bundle of hyperplanes specified below. Its second $\ell$-adic Betti number is at least $g$ for $\ell\ne p$, so it is not isomorphic to $\Fl(k^g)$.
\end{theorem}

\begin{proof}
Let $D$ be the $2g$-dimensional polarized Dieudonn\'e space of $A[p]$ and put
\[
 L=\ker F=\ker V=\operatorname{im}F=\operatorname{im}V,
 \qquad Q=D/L.
\]
Here $L$ is Lagrangian and the pairing identifies $Q$ with $L^\vee$. In every genus the reduced geometric Iwahori fiber maps by a finite universal homeomorphism onto the reduced variety of $F,V$-stable isotropic flags $W_1\subset\cdots\subset W_g$ in $D$, with $\dim W_i=i$. Indeed, Görtz and Yu prove that the de Rham flag morphism is finite and universally injective and identify its geometric image by $F,V$-stability \cite[Definition~4.2, Lemma~4.3 and the paragraph following its proof]{GY}. Taking the fiber over $A$ and passing to reductions gives the assertion, also stated by Hartwig \cite[\S7.2, p.~200, after Definition~7.3]{Hartwig}. We compute components and dimensions in this flag variety.

Put $W=W_g$, $T=(W+L)/L\subset Q$ and $a=\dim T$. Then $S=W\cap L=\operatorname{ann}(T)$ has dimension $g-a$. The semilinear maps $F,V$ factor through isomorphisms $Q\to L$ (with the corresponding Frobenius twists). Thus stability of $W$ means that $F(T),V(T)\subset S$. The two inclusions are equivalent by the adjointness relation $\langle Fx,y\rangle=\langle x,Vy\rangle^p$. If $t_i$ lift a basis of $T$, the equations are $\langle t_i,Ft_j\rangle=0$ for all $i,j$. They depend only on $T$.

The form induced on $Q$ is $h(x,y)=\langle x,Fy\rangle$, where the pairing is evaluated on lifts to $D$. It is nondegenerate and $p$-semilinear in the second argument. In a basis of $Q$ over $k=\overline{\mathbb F}_p$, write $h(x,y)=x^{\mathsf t}M y^{(p)}$. Put $\Phi(C)=(C^{(p)})^{-\mathsf t}$ on $\GL_g$. Since $\Phi^2$ is the $p^2$-power Frobenius, Lang--Steinberg gives $C\in\GL_g(k)$ with $M=C^{-1}\Phi(C)$. The change of basis $B=C^{\mathsf t}$ over $k$ then gives
\[
       B^{\mathsf t}M B^{(p)}
       = C\bigl(C^{-1}(C^{(p)})^{-\mathsf t}\bigr)(C^{(p)})^{\mathsf t}
       = I_g .
\]
This is also the normalization of \cite[Corollary~2.7]{Cheng}, with the arguments interchanged. In this basis the isotropy equations become $T\perp T^{(p)}$ for the standard dot product. When $a=1$, they cut out the smooth degree-$(p+1)$ hypersurface $H$ in the statement. It is irreducible for $g\ge3$, since two positive-degree projective hypersurfaces in $\mathbb P^{g-1}$ would intersect and make their union singular.

For general $a$ the subvariety of $\Gr(a,Q)$ so defined, if nonempty, has dimension $a(g-2a)$. In a Grassmannian chart its $a^2$ equations have independent differentials. Indeed, the differentiated Frobenius terms vanish and the map on tangent vectors sends $\delta\in\operatorname{Hom}(T,Q/T)$ to $(\langle\delta t_i,Ft_j\rangle)_{ij}$. The induced map $Q/T\to F(T)^\vee$ is surjective by nondegeneracy and isotropy. This proves the dimension assertion and also gives $a\le g/2$. For each such $T$, choices of $W$ form an affine space of dimension $a(a+1)/2$: in the symplectic space $S^\perp/S$, they are the Lagrangians transverse to $L/S$, hence are graphs governed by symmetric matrices. This argument holds also for $p=2$.

On $W$, the map $F$ has rank $a$ and square zero. For a square-zero semilinear operator of rank $a$ on an $m$-space, its variety of stable complete flags has dimension at most
\[
                 B(m,a)=\binom{m-a}{2}+\binom a2.
\]
To see this by induction, the first line lies in the kernel. Lines in the image have dimension of choice $a-1$ and yield rank $a-1$ on the quotient. The other lines have dimension of choice at most $m-a-1$ and preserve rank $a$ on the quotient. Each nonempty branch gives precisely the asserted upper bound by the binomial recursion. Imposing $V$-stability can only decrease the dimension. Adding the three bounds gives
\[
 a(g-2a)+\frac{a(a+1)}2+B(g,a)=\binom g2-\binom a2.
\]
Consequently every stratum with $a\ge2$ has dimension strictly smaller than $d$.

For $a=0$ one has $W=L$. Its complete flags give the flag component of Görtz and Yu. For $a=1$, write $E=F(T)+V(T)\subset S$. Its dimension is two except at finitely many lines $T$: the equality $F(T)=V(T)$ means that $T$ is fixed by the invertible semilinear map $V^{-1}F$ on $Q$ with scalar action $c\mapsto c^{p^2}$. Its projective fixed-point set is finite by Lang's theorem. The exceptional lines give a locus of dimension strictly below $d$, by the preceding flag bound, since $\dim H=g-2>0$.

Suppose now $\dim E=2$ and put $n=g-1$. For a complete flag $0=W_0\subset\cdots\subset W_{n+1}=W$, put $s=\max\{i:W_i\subseteq S\}$. The intersections $W_i\cap S$ repeat exactly once, since $W_s=W_{s+1}\cap S$. Deleting the repeated term gives the complete flag in $S$ defined by
\[
 S_j=W_j\quad(0\le j\le s),\qquad
 S_j=W_{j+1}\cap S\quad(s\le j\le n).
\]
Fix a generator of $W/S$ and choose its lift $w$ in $W_{s+1}$. Every subsequent subspace is $W_i=S_{i-1}+kw$ for $s<i\le n+1$. Since $F$ and $V$ vanish on $S$ and $F(w),V(w)$ span $E$, stability of the flag is equivalent to $E\subseteq S_s$.

For $s\ge2$, the condition $E\subseteq S_s$ has codimension $2(n-s)$ in $\Fl(S)$, as one sees by projecting to $\Gr(s,S)$ and choosing $S_s/E$ in $S/E$. For $s<2$ it is impossible. Once the complete flag $S_\bullet$ is fixed, the possible lifts modulo $S_s$ form an affine space under $S/S_s$, of dimension $n-s$. Thus for fixed $W$ the flags in each nonempty stratum have dimension
\[
          \binom n2-2(n-s)+(n-s)=\binom n2-(n-s).
\]
Only $s=n$, or equivalently $W_{g-1}=S$, can contribute in dimension $d$.

The closure of the locus with $a=1$ and $W_{g-1}=S$ has the following description in the flag model. Let $T$ run over $H$ and let $S=\operatorname{ann}(T)\subset L$ define the bundle $\mathcal U$. Choose any full flag in $S$, followed by any line in $S^\perp/S$ for $W_g/S$. All these flags are stable since $F(S^\perp),V(S^\perp)\subset S$. This also includes the limiting choice $W_g=L$. The map from the indicated flag and projective bundles identifies its source with a closed subvariety of the flag model: $W_{g-1}$ recovers $S$, and its annihilator in $Q$ recovers $T$. The base $H$ and fibers are irreducible. The dimension is
\[
                    (g-2)+\binom{g-1}2+1=d.
\]
Its generic $W_g$ differs from $L$. This proves exhaustiveness in the specified fiber. Both fiber components are closed in $\SI$ and have dimension $d=\dim\SI$ by Theorem~\ref{thm}. Hence both are irreducible components of $\SI$.

Finally, the projective bundle formula gives $b_2=b_2(H)+(g-2)+1$ on the second model. The hyperplane class gives $b_2(H)\ge1$. Finite universal homeomorphisms preserve prime-to-$p$ \'etale cohomology, whereas $b_2(\Fl(k^g))=g-1$. This proves the last assertion.
\end{proof}

The dual chain reverses the roles of the two principally polarized endpoints. It gives a further top-dimensional family over each fixed superspecial terminal abelian variety. For the second component of Theorem~\ref{vertical}, the other endpoint varies in dimension $g-1$. Indeed the possible $W_g$ with $a=1$ have dimension $\dim H+1$, and different flags with the same $W_g$ have the same polarized endpoint. For fixed polarized source and target, the $p$-isogenies of the required polarization multiplier form a finite set: the multiplier fixes the positive Rosati norm on their integral Hom lattice. Thus passing from these kernels to the polarized quotients preserves the dimension of their image. In particular, endpoint reversal gives components with positive-dimensional image under $\pi_0$.
\section{The three-dimensional components in genus three}

In this section $g=3$. Write $\mathcal{S}_3\subset\mathcal{A}_3$ for the supersingular locus and $\pi\colon\SI\to\mathcal{S}_3$ for the restriction of $\pi_0$.
Shimada and Takamatsu describe the basic affine Deligne--Lusztig variety for this hyperspecial base. They determine its strata after perfection and their closure relations in terms of the Bruhat--Tits building \cite[Theorem~3.4]{ST}. To describe the fibers of $\pi$, we use Hartwig's calculation of the Iwahori flags.
For a point $A$ of $\mathcal{S}_3$, let $a(A)$ denote its $a$-number.
We use Hartwig's notation $s_{i_1\cdots i_r}=s_{i_1}\cdots s_{i_r}$
for the simple reflections of the affine Weyl group, and $\tau$ for
the length-zero element in the Siegel admissible set.

\paragraph{Classification.}
The following list indexes all three-dimensional irreducible components of
$\SI$. We use the finite universal homeomorphism of Section~\ref{sec:superspecial-fiber} from each reduced geometric fiber to its flag model. Hartwig describes these models explicitly in genus three \cite[\S9]{Hartwig}.
\begin{enumerate}
\item For every superspecial point $A$ there are two components in
      $\pi^{-1}(A)$. The first is the full flag variety of $k^3$.
      The second has flag model $Z$, a $\mathbb P^1$-bundle over a
      $\mathbb P^1$-bundle over the smooth Hermitian curve
      \[
         x^p z+y^{p+1}+xz^p=0\qquad\text{in }\mathbb P^2_k.
      \]
\item For each irreducible component $C$ of the locus $a(A)=2$
      in $\mathcal{S}_3$, there are two components with image
      $\overline{C}$. They are the closures of the two families over
      the generic point of $C$. In Hartwig's Table~9.3 the geometric generic fiber models are
      $X\simeq\mathbb P^1\times\mathbb P^1$ with generic KR index $s_{3120}\tau$,
      and $Y\simeq\mathrm{Bl}_{\mathrm{pt}}\mathbb P^2$ with generic KR index $s_{2301}\tau$.
\item For each irreducible component $D$ of $\mathcal{S}_3$ there are
      three components with image $D$. Their geometric generic fiber models are the three projective lines
      $X,Y,Z$ of Hartwig's Table~9.5. In chain order their generic KR indices are
      $s_{2301}\tau$ on $X$, $s_{3010}\tau$ on the middle line $Y$, and $s_{3230}\tau$ on $Z$.
\end{enumerate}
Thus if $n_0,n_1,n_2$ count, respectively, superspecial points,
irreducible curves in the $a=2$ locus, and irreducible components of
$\mathcal{S}_3$, the number of three-dimensional components is
$2n_0+2n_1+3n_2$.

\begin{proof}
Hartwig proves that $\mathcal{S}_3$ is the disjoint union of the
superspecial stratum $\mathrm{EO}_{\mathrm{id}}$, the curve stratum
$\mathrm{EO}_{s_3}$, and the dense open surface
$U=\mathcal{S}_3\cap\mathrm{EO}_{s_{323}}$. They have $a$-numbers
$3,2,1$, respectively. The other $p$-rank-zero stratum,
$\mathrm{EO}_{s_{23}}$, is disjoint from $\mathcal{S}_3$
\cite[Theorem~5.1 and Table~4.2]{Hartwig}.

Over the superspecial stratum, Hartwig's Theorem~1.1 gives two
three-dimensional components in the flag model, together with surfaces
indexed by the $\mathbb F_{p^2}$-points of the Hermitian curve.
Only the two threefolds contribute to the list. The flag component
itself is obtained by choosing an arbitrary full flag of subgroup
schemes in $A[F]\simeq\alpha_p^3$. These flags form the ordinary
full flag variety of a three-dimensional vector space.

Over $\mathrm{EO}_{s_3}$ the two irreducible surfaces in the flag model
intersect along a projective line, which is the exceptional curve on the
blow-up. The matrices in Tables~9.3 and~15.2 identify the two dense KR pieces.
On the $s_{3120}\tau$ piece the plane $W_2=\langle e_5,e_6\rangle$ is fixed and the line $W_1$ varies, as on $X$.
On the $s_{2301}\tau$ piece $W_1=\langle e_6\rangle$ is fixed and $W_2$ varies, as on $Y$. Over $U$, Table~9.5 gives a chain of three projective lines.
The two end lines are disjoint, and each meets the middle line at one
point. Table~15.4 distinguishes the three lines by the indices of their
dense KR pieces \cite[Tables~9.3, 9.5, 15.2 and 15.4]{Hartwig}.
These descriptions hold over algebraic closures of the function fields
of the respective base components, since the flag model is determined
by the polarized $p$-torsion. The distinct KR indices distinguish
the top-dimensional components in each such geometric generic fiber
over the function field itself. Thus taking their closures gives two
distinct irreducible threefolds over each curve and three over each
surface.

For exhaustiveness, let $T$ be a three-dimensional irreducible
component, and consider the generic point of its image. Over the
three base strata of dimensions $e=0,1,2$, every fiber has dimension
at most $3-e$. The dimension formula for a dominant morphism therefore
forces the image of $T$ to be dense in a component of the corresponding
stratum and its generic fiber to have dimension $3-e$. This gives
precisely the cases above. Conversely, Theorem~\ref{thm} gives $\dim\SI=3$, so every listed threefold is an irreducible component.
\end{proof}

\section{A non-superspecial generic KR index in every odd genus}
Return to arbitrary odd genus $g\ge3$. Let $w_A$ be the longest element of $\langle s_1,\ldots,s_{g-1}\rangle\simeq\mathfrak S_g$. The flag components have generic KR index $w_A\tau$ \cite[Proposition~8.9]{GY}. In every odd genus $g\ge3$ there are top components with generic index
\begin{equation}\label{example}
                 x=s_0(s_1w_A\tau)s_0.
\end{equation}
Here $\tau$ induces the diagram involution $i\mapsto g-i$. For a verification, work in the adjoint apartment with base alcove $1/2>a_1>\cdots>a_g>0$. Then $s_0$ sends $a_1$ to $1-a_1$, and $w_A\tau$ sends $a$ to $\tfrac12\mathbf1-a$. The action of $x$ is
\[
 a\longmapsto (1/2+a_2,-1/2+a_1,1/2-a_3,\ldots,1/2-a_g).
\]
Consequently $x(a)-a$ belongs to $[-1/2,1/2]^g$ at every vertex of the closed alcove. This cube is the convex hull of the Weyl orbit of the Siegel cocharacter in the adjoint apartment. The Kottwitz invariant is that of $\mu$, so $x$ is permissible, hence admissible by the symplectic minuscule theorem \cite{KR}. Write $y=s_1w_A\tau$. Its length is $d-1$. Since $x\tau^{-1}=s_0(s_1w_A)s_g$, the two distinct new generators give $\ell(x)=d+1$. The $\operatorname{Ad}(\tau)$-stable support of $s_1w_A$ lies in $\{s_1,\ldots,s_{g-1}\}$. The finite-support decomposition of Görtz and He \cite[Proposition~4.1.1]{GHfinite}, in its Iwahori form recalled by Shimada and Takamatsu \cite[Proposition~2.1]{ST}, identifies $X_y(\dot\tau)$ with a disjoint union of classical Deligne--Lusztig varieties of dimension $\ell(y)=d-1$. The closed branch of reduction of $x$ by $s_0$ is an $\mathbb A^1$-fibration over $X_y(\dot\tau)$ up to universal homeomorphism \cite[Proposition~2.5]{HNY}. Thus $x$ attains dimension $d$ in the basic locus. Its length $d+1$ exceeds the greatest dimension of a superspecial KR stratum. In particular these components have a different generic KR index from the Görtz--Yu flag components.

For comparison, Bonan's calculation gives five distinct KR indices supporting a basic intersection of dimension three in genus three. In genus five the corresponding number is twelve, of which eleven are non-superspecial \cite[\S3.2, pp.~45--46]{Bonan}. These are numbers of generic KR indices. A fixed such index can support several components.
\section{An index for every top-dimensional component}\label{sec:reduction-index}

In the basic class $[b]$ of Section~\ref{sec:unipotent}, choose the representative $b=\dot\tau$, where $\tau$ has length zero. Let
\[
 J_b(\mathbb Q_p)=\{j\in G(\breve{\mathbb Q}_p):j^{-1}b\sigma(j)=b\}.
\]
The following finite rule produces the local component orbits and their stabilizers. It also specifies a dense model of each component up to perfection.

For every $x\in\Adm(\mu)$ choose one Deligne--Lusztig reduction tree, retaining distinct paths even if they end with the same label. To construct a node with label $v$, first use length-preserving simple conjugations to reach $v'$ with $\ell(sv's)=\ell(v)-2$, and give the node two children $sv'$ and $sv's$. If no such move exists, $v$ is terminal. The Red--Min theorem of He and Nie \cite[Theorem~2.10]{HN} gives the stopping criterion. Every branch is finite by strict decrease of length, as in the reduction-tree construction of He, Nie and Qingchao Yu \cite[\S\S3D--3E]{HNY}. Since $G$ is split, $\sigma$ acts trivially on its affine Weyl datum and every intermediate index stays in $\Adm(\mu)$ by Schremmer and Viehmann \cite[Remark~4.3]{SV}. Write $e(\gamma)$ for the terminal label of a path $\gamma$, $i(\gamma)$ for the number of edges lowering length by one, and $j(\gamma)$ for the number lowering length by two.

Retain precisely the following pairs:
\begin{equation}\label{eq:component-paths}
 (x,\gamma)\quad\text{such that}\quad
 [\dot e(\gamma)]=[b],\qquad
 \ell(e(\gamma))+i(\gamma)+j(\gamma)=d .
\end{equation}
In the first condition $\dot e(\gamma)$ denotes a monomial representative of the endpoint. The Kottwitz class is fixed throughout, so this test asks whether the endpoint has zero Newton translation in the adjoint apartment. Equivalently, its affine transformation there has finite order. Both tests in \eqref{eq:component-paths} are therefore finite Weyl-group calculations.

For each retained pair there is one $J_b(\mathbb Q_p)$-orbit of local top-dimensional components. Its stabilizer $K_\gamma$ is computed as follows. At the terminal label the minimal-length normal form is $u\tau$, after further length-preserving conjugations, with $u\in W_S$ and $W_S$ finite. Take $S$ to be the smallest $\operatorname{Ad}(\tau)\sigma$-stable set of affine simple reflections containing the support of $u$. Indeed, the straight factor in the minimal-length normal form has length $\langle2\rho,\nu_b\rangle=0$ and is therefore the unique length-zero element in this Kottwitz class. Let $\mathcal P_S$ be the corresponding standard parahoric subgroup over $\breve{\mathbb Q}_p$, and set
\[
 K_\gamma=J_b(\mathbb Q_p)\cap\mathcal P_S .
\]
Different choices of representatives transport the stabilizer by conjugation. Let $D_\gamma$ be the classical Deligne--Lusztig variety attached to $u$ in the flag variety of the reductive quotient of $\mathcal P_S$, with Frobenius induced by $\operatorname{Ad}(\dot\tau)\sigma$. The minimal choice of $S$ makes $D_\gamma$ irreducible. The explicit description of the stabilizer and the finite Deligne--Lusztig variety is given in \cite[proof of Proposition~3.1.4]{ZZ}.

To verify completeness, the reduction-tree decomposition \cite[Proposition~3.9 and Remark~3.10]{HNY} gives, for every path with the right endpoint class, a locally closed piece of $X_x(b)$ of the form
\[
             J_b(\mathbb Q_p)\times^{K_\gamma}Y_\gamma .
\]
Up to universal homeomorphisms, $Y_\gamma$ is an iterated Zariski-locally trivial fibration over $D_\gamma$, with $i(\gamma)$ successive $\mathbb G_m$ fibers and $j(\gamma)$ successive $\mathbb A^1$ fibers in their path order. The dimension formula for reduction paths in Felix Schremmer, Ryosuke Shimada and Qingchao Yu \cite[\S2.4]{SSY} gives $\dim Y_\gamma=\ell(e(\gamma))+i(\gamma)+j(\gamma)-\langle 2\rho,\nu_b\rangle$. Here $\nu_b$ is central, so the last term vanishes. This formula applies to each path for arbitrary $x$. The translates of $Y_\gamma$ are indexed by $J_b(\mathbb Q_p)/K_\gamma$. The fibration description and the statements on components hold in mixed characteristic, where one uses perfect schemes. See also \cite[Propositions~2.3 and~2.5]{HeComp} for the reduction-path enumeration. A top-dimensional component has its generic point in one unique KR stratum and one unique path piece. Conversely the closure of any translate of a retained piece is irreducible of dimension $d$ and is consequently a component. Two such closures can coincide only if their dense pieces coincide. This proves the asserted bijection. In particular $D_\gamma\times\mathbb A^{i(\gamma)+j(\gamma)}$ is a birational model after perfection. The argument describes a dense open up to perfection and determines its closure inside the moduli space. It does not prescribe an abstract isomorphism between that proper closure and a chosen compactification of the dense model.

We record the passage to the global components. Use the adelic Siegel moduli problem at prime-to-$p$ level $K^p$, and write $I_{\mathrm{fr}}$ for the $\mathbb Q$-group of rational polarization-similitude quasi-isogenies of a fixed superspecial polarized framing abelian variety. Identify $I_{\mathrm{fr}}(\mathbb Q_p)=J_b(\mathbb Q_p)$ and $I_{\mathrm{fr}}(\mathbb A_f^p)=G(\mathbb A_f^p)$ by the framing. Then the actual global components, including their level data, are indexed by
\begin{equation}\label{eq:component-doublecosets}
 \coprod_{(x,\gamma)\ \text{in }\eqref{eq:component-paths}}
 I_{\mathrm{fr}}(\mathbb Q)\backslash
 \left( J_b(\mathbb Q_p)/K_\gamma\ \times\ G(\mathbb A_f^p)/K^p \right).
\end{equation}
For a moduli convention fixing the prime-to-$p$ Weil-pairing multiplier, take the summands on the prescribed part of the adelic moduli space. The underlying supersingular polarized abelian varieties of dimension $g$ form a single rational polarized isogeny class over every algebraically closed field of characteristic $p$. In fact, two such varieties $(A_1,\lambda_1)$ and $(A_2,\lambda_2)$ admit a quasi-isogeny $f\colon A_1\dashrightarrow A_2$ satisfying $f^*\lambda_2=\lambda_1$ \cite[Proposition~2.2, p.~377, with $F=\mathbb Q$]{YuMass}. To see this directly, choose a supersingular elliptic curve $E$ and identify both underlying abelian varieties with $E^g$ up to isogeny. Relative to the product polarization, each polarization gives a positive definite Hermitian form over $D_{p,\infty}=\operatorname{End}^0(E)$ with its canonical involution. An orthogonal basis diagonalizes the form with entries $d_i\in\mathbb Q_{>0}$. The Hasse--Schilling norm theorem gives $\operatorname{Nrd}(D_{p,\infty}^\times)=\mathbb Q_{>0}$ \cite[Main Theorem~14.7.4]{Voight}. Rescaling the $i$th basis vector by an element of reduced norm $d_i^{-1}$ makes each diagonal entry one. For $p>2$, \eqref{eq:component-doublecosets} follows immediately from basic uniformization \cite[Theorem~6.30]{RZ} and the perfected local identification \cite[Proposition~5.1]{GHN}.

Here is also a generic-point justification of \eqref{eq:component-doublecosets} valid at $p=2$. Over an algebraically closed extension $K/k$, the preceding polarized-isogeny result supplies a rational marking from the framing object to the first member of a supersingular chain. Fix such a marking. It gives a polarized chain of Dieudonn\'e lattices at $p$ and prime-to-$p$ lattice and level data. Two such markings of the same chain differ by an element of $I_{\mathrm{fr}}(\mathbb Q)$, since endomorphisms of a constant abelian variety are invariant under algebraically closed field extension. Conversely these data recover the chain functorially over perfect fields: first realize the prime-to-$p$ lattices by an isogeny of the constant framing object, then clear a common power of $p$ in the local marking and take the quotients by the corresponding finite subgroup schemes of its $p$-power torsion. The compatible pairings induce the polarizations; the rational scaling is fixed by their lattice types (at the first vertex the polarization is principal). The prime-to-$p$ marking gives the required level structure. Clearing different denominators gives canonically isomorphic marked objects. This gives the usual double-coset equivalence on points over every algebraically closed extension of $k$.

In particular the generic point of each irreducible perfected path piece with a fixed tame marking gives a rational map to the global moduli space, by this construction over its perfect function field. The construction spreads to a dense open: the specified chain consists of finitely many subgroup schemes of fixed bounded order and their quotient isogenies. Their defining equations and maps descend to a finite-type model after a finite Frobenius pullback and shrinking the base. Conversely, at a geometric generic point of a global component the rational marking exists over its algebraic closure. If its marked local and global points have function fields of different apparent sizes, pass to the algebraic closure of the field of definition of the global point inside the common field. The quasi-isogeny from the constant framing variety descends to this algebraically closed field by invariance of $\operatorname{Hom}$; hence the marked local and global points have the same transcendence degree. A global point of transcendence degree $d$ therefore lifts to a generic point of a retained piece. Two generic pieces, or two tame markings, have the same global image precisely up to the displayed diagonal $I_{\mathrm{fr}}(\mathbb Q)$ action, by applying the point equivalence over a common algebraically closed field. This proves the component formula without a characteristic restriction. Finally, the subgroup fixing a specific local piece and tame marking is finite: it is integral at all finite places up to conjugacy, its rational positive multiplier is a unit at every finite place and hence is one, and the multiplier-one group is compact at infinity. At the fine full level $N\ge3$ a finite-order element acting trivially modulo $N$ is the identity. The corresponding dense piece thus maps generically injectively on geometric points, giving the asserted birational model after perfection also for the global component.

\section*{Acknowledgement}
OpenAI's GPT-6.2 Astra model was used in Codex to search the literature, develop the arguments for the dimension bound and the component descriptions, check the block counts and symplectic pairing calculations, and draft the manuscript in \LaTeX.  The author is partially supported by the National Natural Science Foundation of China grant No.~12331002 and No.~12271410.  He thanks Chia-Fu Yu for helpful discussions.


\begin{thebibliography}{10}
\bibitem{Bonan} E. Bonan, \emph{Deligne--Lusztig reduction in the case of an affine Weyl group}, master's thesis, Università degli Studi di Padova, 2018/19, \S3.2. \url{https://hdl.handle.net/20.500.12608/23605}.
\bibitem{Cheng} R. Cheng, $q$-bic forms, \emph{J. Algebra} \textbf{675} (2025), 196--236. \url{https://doi.org/10.1016/j.jalgebra.2025.03.031}.
\bibitem{GHKR} U. Görtz, T. J. Haines, R. E. Kottwitz and D. C. Reuman, Affine Deligne--Lusztig varieties in affine flag varieties, \emph{Compos. Math.} \textbf{146} (2010), 1339--1382. \url{https://arxiv.org/abs/0805.0045}.
\bibitem{GHfinite} U. Görtz and X. He, Basic loci of Coxeter type in Shimura varieties, \emph{Camb. J. Math.} \textbf{3} (2015), 323--353.
\bibitem{GHN} U. Görtz, X. He and S. Nie, Basic loci of Coxeter type with arbitrary parahoric level, \emph{Canad. J. Math.} \textbf{76} (2024), 126--172. \url{https://doi.org/10.4153/S0008414X22000608}.
\bibitem{GY} U. Görtz and C.-F. Yu, The supersingular locus in Siegel modular varieties with Iwahori level structure, \emph{Math. Ann.} \textbf{353} (2012), 465--498. \url{https://doi.org/10.1007/s00208-011-0689-5}.
\bibitem{Hartwig} P. Hartwig, On the reduction of the Siegel moduli space of abelian varieties of dimension 3 with Iwahori level structure, \emph{Münster J. Math.} \textbf{4} (2011), 185--226.
\bibitem{HeDim} X. He, Geometric and homological properties of affine Deligne--Lusztig varieties, \emph{Ann. of Math.} (2) \textbf{179} (2014), 367--404. \url{https://doi.org/10.4007/annals.2014.179.1.6}.
\bibitem{HeComp} X. He, \emph{Irreducible components of affine Lusztig varieties}, \url{https://arxiv.org/abs/2502.16441}.
\bibitem{HN} X. He and S. Nie, Minimal length elements of extended affine Weyl groups, \emph{Compos. Math.} \textbf{150} (2014), 1903--1927. \url{https://doi.org/10.1112/S0010437X14007349}.
\bibitem{HNY} X. He, S. Nie and Q. Yu, Affine Deligne--Lusztig varieties with finite Coxeter parts, \emph{Algebra Number Theory} \textbf{18} (2024), 1681--1714. \url{https://doi.org/10.2140/ant.2024.18.1681}.
\bibitem{HY} X. He and Q. Yu, Dimension formula for the affine Deligne--Lusztig variety $X(\mu,b)$, \emph{Math. Ann.} \textbf{379} (2021), 1747--1765. \url{https://doi.org/10.1007/s00208-020-02102-5}.
\bibitem{KR} R. E. Kottwitz and M. Rapoport, Minuscule alcoves for $\mathrm{GL}_n$ and $\mathrm{GSp}_{2n}$, \emph{Manuscripta Math.} \textbf{102} (2000), 403--428.
\bibitem{RZ} M. Rapoport and T. Zink, \emph{Period Spaces for $p$-divisible Groups}, Annals of Mathematics Studies 141, Princeton University Press, 1996.
\bibitem{SSY} F. Schremmer, R. Shimada and Q. Yu, \emph{Affine Deligne--Lusztig varieties of positive Coxeter type}, arXiv:2312.02630v5 (2026). \url{https://arxiv.org/abs/2312.02630}.
\bibitem{SV} F. Schremmer and E. Viehmann, \emph{Affine Deligne--Lusztig varieties beyond the minute case}, arXiv:2511.08879 (2025). \url{https://arxiv.org/abs/2511.08879}.
\bibitem{ST} R. Shimada and T. Takamatsu, On the supersingular locus of the Siegel modular variety of genus $3$ or $4$, to appear in \emph{Ann. Inst. Fourier (Grenoble)}. \url{https://arxiv.org/abs/2403.19505}.
\bibitem{Voight} J. Voight, \emph{Quaternion Algebras}, Graduate Texts in Mathematics 288, Springer, Cham, 2021. \url{https://doi.org/10.1007/978-3-030-56694-4}.
\bibitem{YuMass} C.-F. Yu, On the mass formula of supersingular abelian varieties with real multiplications, \emph{J. Aust. Math. Soc.} \textbf{78} (2005), 373--392. \url{https://doi.org/10.1017/S1446788700008582}.
\bibitem{ZZ} R. Zhou and Y. Zhu, Twisted orbital integrals and irreducible components of affine Deligne--Lusztig varieties, \emph{Camb. J. Math.} \textbf{8} (2020), 149--241.
\end{thebibliography}
\end{document}